\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathrsfs}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.75in,centering,headsep=17pt]{geometry}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{20,66,110}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Bidegree bounds for polynomial Goldbach and prime pairs},
 pdfauthor={Meng Tong},pdfsubject={Mathematics -- Number Theory},
 pdfkeywords={prime polynomials, Goldbach problem, Betti numbers, finite fields}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\M}{\mathcal M}
\newcommand{\sh}{\mathscr L}
\newcommand{\sg}{\mathfrak S}
\newcommand{\ee}{\mathrm e}
\newcommand{\Fq}{\F_q}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[1]
\begin{document}
\title[Bidegree bounds for polynomial prime problems]{Bidegree bounds for polynomial Goldbach\\ and prime pairs}
\author{Meng Tong}
\date{December 12, 2026}
\subjclass[2020]{Primary 11T55, 11N05. Secondary 14F20, 11T06}
\keywords{Polynomial Goldbach problem, prime pairs, Betti numbers, M\"obius sums}
\begin{abstract}
We bound the Betti numbers of a quadratic local system one degree at
a time and apply the bound to two prime problems over \(\Fq[T]\).
For every fixed odd prime power \(q\ge 50\,000\), we obtain a uniform
power saving of \(1/7\,000\) in the von Mangoldt sums for polynomial
Goldbach and prime pairs. The first polynomial is monic of degree \(n\).
The Goldbach target is any monic polynomial of degree \(n+1\), and
the shift in the prime-pair problem is any nonzero polynomial of
degree less than \(n\). For \(q\ge 10^{10}\) we recover the error
\(O_q(q^{23n/24})\) obtained by Gou, Wang and Xu for \(q>10^{200}\).
We use their vanishing theorem and sharpen the estimate for the
remaining cohomology by slicing in the original parameters of a
system of bidegree at most \((1,1)\).
\end{abstract}
\maketitle

\section{Two binary prime problems}\label{sec:intro}
For a prime power \(q\), let \(\M_n\) denote the monic polynomials of degree \(n\) in \(\Fq[T]\),
with \(\M_0=\{1\}\). We call monic irreducibles primes and take all divisors monic. Write
\(\Lambda(P^a)=\deg P\) for a prime \(P\) and \(a\ge1\), and set
\(\Lambda=0\) otherwise. For \(D\ne0\) put
\begin{equation}\label{eq:ss}
 \sg_q(D)=
 \prod_{P\mid D}(1-|P|^{-1})^{-1}
 \prod_{P\nmid D}\left(1-\frac{1}{(|P|-1)^2}\right),
 \qquad |P|=q^{\deg P}.
\end{equation}
We treat the following two cases together. In both, \(F\in\M_n\)
and \(G=D+\sigma F\) belongs to \(\M_m\).
\[
\begin{array}{lclc}
\toprule
 \text{problem}&\sigma&\text{condition on }D&m\\
\midrule
\text{Goldbach}&-1&D\in\M_{n+1}&n+1\\
\text{prime pairs}&+1&0\ne D,\ \deg D<n&n\\
\bottomrule
\end{array}
\]

\begin{theorem}\label{th:main}
Fix an odd prime power \(q\ge50\,000\). In both cases above,
uniformly for all the indicated \(D\) and \(n\ge1\),
\begin{equation}\label{eq:main}
 S_\sigma(D,n):=\sum_{F\in\M_n}\Lambda(F)\Lambda(D+\sigma F)
   =q^n\sg_q(D)+O_q\big(q^{(1-\eta)n}\big).
\end{equation}
One can take \(\eta=1/7\,000\) throughout this range and
\(\eta=1/24\) for \(q\ge10^{10}\).
\end{theorem}

\begin{corollary}\label{cor:primes}
The number of \(F\in\M_n\) for which \(F\) and \(D+\sigma F\) are
both prime is
\[
 \frac{q^n\sg_q(D)+O_q(q^{(1-\eta)n})}{nm}.
\]
In particular, for each such field, every target or
shift in the table has a solution once \(n\) is sufficiently large
in terms of \(q\) alone.
\end{corollary}

\begin{proof}
There are at most \(\sum_{a=2}^j q^{j/a}\le j q^{j/2}\) proper prime
powers of degree \(j\). Each of \(F\) and \(G\) determines the other,
so these powers contribute \(O((n+1)^3q^{(n+1)/2})\) to the weighted
sum. Each remaining nonzero term has weight \(nm\).
For odd \(q\) we have \(\sg_q(D)\ge\sg_q(1)>0\), since the second
product in \eqref{eq:ss} converges absolutely with positive factors.
\end{proof}

\subsection*{Comparison and inputs}
For odd characteristic \(p\) and \(q>685090p^2\), Sawin and
Shusterman \cite[Theorems~1.1 and~6.3, Remark~1.2]{SS} treat fixed
shifts and discuss Goldbach. Their Theorem~6.3 gives a weighted
asymptotic uniform over monic shifts of degree less than \(n\).
Gou, Wang and Xu \cite[Theorems~1.5 and~1.6]{GWX} obtained the
two uniform estimates above for odd \(q>10^{200}\) with error
\(O_q(q^{23m/24})\). For fixed \(q\) this is \(O_q(q^{23n/24})\),
since \(m\in\{n,n+1\}\). Theorem~\ref{th:main} gives two comparisons.
\begin{itemize}
\item For \(q\ge50\,000\) we extend the range of fields with a
uniform power saving of \(1/7\,000\). This includes the prime field
of order \(65\,537\), outside both cited size ranges.
\item For \(q\ge10^{10}\) we retain the saving \(1/24\) of Gou,
Wang and Xu while lowering their field-size threshold.
\end{itemize}
For a different approach to fixed shifts in characteristic two, see
Conn \cite[Theorem~1.4]{Conn}.

We follow the divisor decomposition of \cite[\S7]{GWX}. We use
Sawin's estimate for squarefree progressions \cite[Proposition~8.16]{Sawin}
and the singular series computation of \cite[Proposition~6.2]{SS}.
For long divisors we take the vanishing range from Gou, Wang and Xu
\cite[Proposition~7.2, arXiv v1]{GWX}, who use the cohomological
sieve of Das and Howe \cite{DH}. We use no ratios hypotheses.

\subsection*{Where the field size enters}
After divisor switching, \cite[Proposition~7.3]{GWX} bounds the
trace by multiplying the total Betti number by the largest permitted
Frobenius weight. We keep their B\'ezout coordinates and improve the
Betti estimate for the degrees left by their vanishing theorem.
With \(c\) auxiliary variables and at most \(e\) excluded hyperplanes,
Theorem~\ref{th:graph} gives
\[
 b^i(Y,\sh)\le 4t^{-i}K(t)^c(1+t)^e,\qquad
 K(t)=\frac{1+3t}{1-t},\quad 0<t<1.
\]

\section{A Betti bound in each degree}\label{sec:geom}
We slice the original parameter space down to dimension \(i\), keeping
all auxiliary variables. The resulting factor \(t^{-i}\) in degree
\(i\) combines with the normalized Frobenius weight \(q^{-i/2}\)
to give a geometric series starting near \(L/2\) in Section~\ref{sec:mu}.

Throughout this section the ground field is algebraically closed of
characteristic different from two. We use \'etale cohomology with
\(\Q_2\)-coefficients. Write \(b^i(X,\mathcal F)=\dim H^i(X,\mathcal F)\)
and omit \(\mathcal F\) for constant coefficients. The subscripts
\(c\) in \(H_c^i\) and \(\chi_c\) denote compact supports.

\begin{theorem}\label{th:graph}
Let \(L,c\ge1\), and let \(Y_0\) be a nonempty open subset of \(\A^L\).
Suppose that projection onto the first factor induces an isomorphism
onto \(Y_0\) from the closed subscheme of \(\A^L\times\A^c\) cut out
by \(c\) equations of degree at most one in each block of variables.
Let \(Y\) be obtained from \(Y_0\) by removing at most \(e\) affine
hyperplanes in \(\A^L\). Let \(\sh\) be the sign summand of the direct
image of \(\Q_2\) under a finite \'etale double cover of \(Y\).
For \(0<t<1\) and \(0\le i\le L\),
\begin{equation}\label{eq:betti}
 b^i(Y,\sh)\le 4t^{-i}K(t)^c(1+t)^e.
\end{equation}
\end{theorem}

The cover may be disconnected.
For any affine plane \(W\subset\A^L\)
of dimension \(d\), the graph over \(Y_0\cap W\) is closed in
\(W\times\A^c\). Thus \(Y_0\cap W\) is affine. Removing hyperplanes
gives a principal open in that affine scheme. All the resulting sets
are smooth of dimension \(d\) when nonempty.

\subsection{The constant sheaf on a plane section}
We first keep all the auxiliary variables and cut only in the first
factor. We will need the following bound even for special planes.

\begin{lemma}\label{lem:middle}
For every affine \(d\)-plane \(W\subset\A^L\) one has
\[
 b^d(Y_0\cap W)\le 2t^{-d}K(t)^c \qquad (0<t<1).
\]
\end{lemma}

\begin{proof}
We may suppose \(Y_0\cap W\ne\varnothing\) and \(d>0\). Identify
\(W\) with \(\A^d\) and bihomogenize the restricted equations to
sections of \(\mathcal O(1,1)\) on \(X=\PP^d\times\PP^c\).
Each section is nonzero, since the common zero scheme in the affine
chart has codimension \(c\) and there are just \(c\) equations.

Use Wan and Zhang \cite[Construction~4.1.1 and Proposition~4.1.3]{WZ}
on \(X\), with boundary the sum of the two hyperplanes at infinity.
This is an effective Cartier divisor with smooth affine complement.
Their bound applies in compactly supported degree
\(\dim X-c=d\). Thus, for the common zero locus \(V\) of \(c\)
general sections on the affine chart,
\begin{equation}\label{eq:wz}
 b^d(Y_0\cap W)=\dim H_c^d(Y_0\cap W,\Q_2)
                 \le \dim H_c^d(V,\Q_2).
\end{equation}
The equality uses smooth duality. No regularity of the special
equations at infinity is required for the inequality.

Under the Segre embedding the general sections are hyperplane
sections. At each step the map from the smooth affine intersection
to the ambient projective space is a locally closed immersion.
Weak Lefschetz \cite[Theorem~2.3.2]{WZ}, applied to the constant
sheaf shifted by the current dimension, gives
\(H^j(V,\Q_2)\simeq H^j(\A^{d+c},\Q_2)\) for \(j<d\).
The groups in degrees \(j>d\) vanish by Artin vanishing.
Consequently \(\dim H_c^d(V,\Q_2)=b^d(V)\le1+|\chi_c(V)|\).

Write \(x,y\) for the two hyperplane classes on \(X\). We claim that
\begin{equation}\label{eq:chi}
 \chi_c(V)=[x^d y^c]\,(1+x)^d(1+y)^c
             \left(\frac{x+y}{1+x+y}\right)^c .
\end{equation}
Indeed, by Bertini the projective complete intersection and its
restrictions to the two boundary divisors and their intersection
are smooth of the expected dimensions, with a negative expected
dimension giving the empty set. The restrictions of
\(\mathcal O(1,1)\) are very ample and the ambient sections give
the full restricted systems. By the normal sequence and the
Gauss--Bonnet formula, the projective Euler characteristic is
the top coefficient of
\[
 (1+x)^{d+1}(1+y)^{c+1}
          \left(\frac{x+y}{1+x+y}\right)^c .
\]
Inclusion-exclusion for compact supports inserts the two factors
\(1-x/(1+x)\) and \(1-y/(1+y)\). This gives \eqref{eq:chi}.

Change the signs of both variables in \eqref{eq:chi}, then use the
formal coefficient identity
\[
 [x^a]f(x)=[u^a](1+u)^{a-1}f\left(\frac{u}{1+u}\right),
\]
which follows by substitution in the residue of \(f(x)x^{-a-1}\,dx\).
Applying it in both variables gives
\begin{equation}\label{eq:positive}
 (-1)^d\chi_c(V)=[u^d v^c]\,
 \frac{1}{(1+u)(1+v)}
 \left(\frac{u+v+2uv}{1-uv}\right)^c .
\end{equation}
Let \(P(u,v)\) denote the last power. All its coefficients \(P_{ab}\)
are nonnegative. The two alternating series in front contribute
coefficients of absolute value one. Hence
\[
 |\chi_c(V)|
 \le\sum_{a=0}^d\sum_{b=0}^c P_{ab}
 \le t^{-d}P(t,1)
 =t^{-d}K(t)^c .
\]
Only the nonnegative series is evaluated at \(v=1\), where it
converges for \(0<t<1\). The result follows from \eqref{eq:wz}
and \(t^{-d}K(t)^c\ge1\).
\end{proof}

\subsection{Removing hyperplanes}
For every \(W\) as above we have
\begin{equation}\label{eq:deletion}
 b^d(Y\cap W)\le 2t^{-d}K(t)^c(1+t)^e.
\end{equation}
To see this, induct on \(e\) simultaneously for all planes, starting
with Lemma~\ref{lem:middle}. Let \(U\) be the open subset of \(W\)
before the last hyperplane \(H\) is removed. If \(U\cap H\) is
empty or all of \(U\), the estimate follows at once. Otherwise
\(U\cap H\) is a smooth divisor in \(U\), and the Gysin sequence
contains
\[
 H^d(U,\Q_2)\longrightarrow H^d(U\setminus H,\Q_2)
 \longrightarrow H^{d-1}(U\cap H,\Q_2)(-1).
\]
The inductive estimates for \(W\) and \(W\cap H\) add with factors
\(1\) and \(t\), proving \eqref{eq:deletion}. This argument allows
repeated hyperplanes and arbitrary incidences among them.

\subsection{The sign summand}
\begin{proof}[Proof of Theorem~\ref{th:graph}]
Choose a flag of successively general affine planes \(W_j\) of
dimension \(j\), starting with \(W_L=\A^L\). Put \(U_j=Y\cap W_j\).
For \(\mathcal F=\Q_2,\sh\) use the same notation for its restrictions
and put \(a_j(\mathcal F)=b^j(U_j,\mathcal F)\).
The open immersion \(U_j\hookrightarrow\PP^j\) is quasi-finite.
Weak Lefschetz applied to \(\mathcal F[j]\) gives, for both systems,
\[
 H^r(U_j,\mathcal F)\longrightarrow H^r(U_{j-1},\mathcal F)
 \quad
 \begin{cases}
 \text{is bijective} & r<j-1,\\
 \text{is injective} & r=j-1 .
 \end{cases}
\]
Thus \(b^i(Y,\sh)\le a_i(\sh)\). The point of choosing the flag
in the first factor is that each \(U_j\) still has a graph with
exactly \(c\) equations and \(c\) auxiliary variables. This allows
us to use \eqref{eq:deletion} with \(d=j\).

The deck involution on the double cover of each \(U_j\) is free
and of order prime to the characteristic. Its alternating trace on
compactly supported cohomology is zero by
Deligne--Lusztig \cite[Theorem~3.2]{DL}. The two eigenspaces give
\(\chi_c(U_j,\Q_2)=\chi_c(U_j,\sh)\), as in \cite[\S7.6]{GWX}.
By smooth duality and self-duality these Euler characteristics also
agree for ordinary cohomology.

For \(i>0\), weak Lefschetz and affine vanishing give the identity
\begin{align*}
 &(-1)^i\big(\chi(U_i,\mathcal F)-\chi(U_{i-1},\mathcal F)\big)\\
 &\hspace{18mm}=a_i(\mathcal F)+a_{i-1}(\mathcal F)
                         -b^{i-1}(U_i,\mathcal F).
\end{align*}
The last two terms on the right have nonnegative sum by injectivity.
Evaluating the left side first with the sign sheaf and then with
the constant sheaf proves
\[
 a_i(\sh)\le a_i(\Q_2)+a_{i-1}(\Q_2).
\]
By \eqref{eq:deletion} this is at most
\(2(1+t)t^{-i}K(t)^c(1+t)^e\). For \(i=0\), \(U_0\) is at most a
point and \(a_0(\sh)\le1\). This proves \eqref{eq:betti}.
\end{proof}

\section{M\"obius sums on affine families}\label{sec:mu}
Let \(q\) be odd, \(L\ge1\), and \(s\in\{1,2\}\). Write \(w\) for
a polynomial of degree less than \(L\), including zero. For
\(1\le i\le s\) take
\begin{equation}\label{eq:forms}
 f_i(w)=a_iw+b_i,\qquad
 0\ne a_i\in\Fq[T],\quad b_i\in\M_{n_i},\quad n_i\ge\deg a_i+L.
\end{equation}
Fix \(0\ne D_0\in\Fq[T]\). If \(s=1\) assume \((a_1,b_1)=1\).
If \(s=2\) assume
\begin{equation}\label{eq:det}
 (a_1,a_2)=1,\qquad (a_1a_2,D_0)=1,\qquad
 a_1b_2-a_2b_1=D_0.
\end{equation}
Put \(R=\sum_i n_i\), \(e=\deg D_0\) and
\(\kappa=\max(0,\lfloor L/2\rfloor-5)\).
The M\"obius function \(\mu\) is zero on nonsquarefree polynomials and
equals \((-1)^r\) on products of \(r\) distinct primes.

\begin{proposition}\label{prop:mu}
For \(q^{-1/2}<t<1\) and data as in \eqref{eq:forms}--\eqref{eq:det},
\begin{align}
 \left|\sum_{\substack{\deg w<L\\(f_i(w),D_0)=1\ \forall i}}
               \prod_{i=1}^s\mu(f_i(w))\right|
 &\le 4q^L K(t)^{2R-s}(1+t)^e
                  \sum_{i=\kappa}^L(t\sqrt q)^{-i} \label{eq:mu}\\
 &\ll_{q,t} q^L K(t)^{2R-s}(1+t)^e(t\sqrt q)^{-L/2}.\notag
\end{align}
\end{proposition}

\begin{proof}
Let \(Y_0\subset\A^L\) be the locus on which each \(f_i\) is
squarefree, and let \(Y\) also require coprimality to \(D_0\).
The assertion is automatic for empty \(Y\). The B\'ezout presentation
in \cite[\S7.6]{GWX}, following \cite[Appendix~B]{Bz}, uses
\begin{equation}\label{eq:bezout}
 A_i f_i+B_i f_i'=1,\qquad
 \deg A_i<n_i-1,\quad \deg B_i<n_i ,
\end{equation}
where \(f_i'=df_i/dT\). Take \(A_i=0\) if \(n_i=1\).
Each block has \(2n_i-1\) auxiliary coordinates and as many
coefficient equations, affine linear separately in the coefficients
of \(w\) and in the auxiliary coordinates.

Over a field a solution exists exactly when \(f_i\) is squarefree.
Then \(B_i\) is the unique inverse of \(f_i'\) modulo \(f_i\) of
degree below \(n_i\), and division determines \(A_i\).
Thus the coefficient determinant is a unit on the solution scheme
by the residue field criterion. Cramer's rule gives the inverse to
projection, so we have the required graph with \(c=2R-s\).

Over \(\overline{\mathbb F}_q\), each distinct geometric root \(\lambda\) of \(D_0\)
excludes \(f_1(w)(\lambda)=0\), an affine hyperplane if
\(a_1(\lambda)\ne0\) and the empty set otherwise. In the two-form case
\eqref{eq:det} gives
\(a_1(\lambda) f_2(w)(\lambda)=a_2(\lambda) f_1(w)(\lambda)\)
with both multipliers nonzero. Hence at most \(e\) hyperplanes suffice,
without adding coordinates for an inverse modulo \(D_0\).

On \(Y\) take the sign sheaf \(\sh\) of the double cover
\(z^2=\prod_i\disc(f_i)\). Both \(Y\) and this cover are defined over
\(\Fq\), even when the individual hyperplanes are not.
By \cite[Proposition~7.2, (7.10)--(7.12)]{GWX},
\[
 H^i(Y_{\overline{\Fq}},\sh)=0\qquad(i<\kappa).
\]
By Pellet's formula the summand on \(Y(\Fq)\) is \((-1)^R\) times
the Frobenius trace of \(\sh\). Indeed the sign of the permutation
of the roots of a squarefree monic polynomial of degree \(n_i\)
is \((-1)^{n_i}\mu(f_i)\), and a square root of its discriminant
is the Vandermonde product.

Since \(\sh\) has weight zero, the trace formula, Deligne's bound
\cite{Weil} and smooth duality bound the term of compactly supported
degree \(2L-i\) by \(q^{L-i/2}b^i(Y_{\overline{\Fq}},\sh)\).
Only \(\kappa\le i\le L\) occur by the cited vanishing and affineness.
Theorem~\ref{th:graph} yields \eqref{eq:mu}. Sum the geometric series
using \(\kappa\ge L/2-6\) to finish.
\end{proof}

\section{From the affine bound to prime correlations}\label{sec:arithmetic}
We give the dependence on the divisor cutoff explicitly. For
\(1/2<\theta<1\) put \(\alpha=\theta-1/2\). Define
\begin{equation}\label{eq:parameters}
 A_\theta=2^{\theta/(1-\theta)}\frac{\ee(1+\theta)}{1-\theta},
 \qquad B_{\theta,t}=t^{-1}K(t)^{4+4/\alpha}(1+t)^{2/\alpha},
\end{equation}
where \(\ee=\exp(1)\).

\begin{proposition}\label{prop:range}
Suppose \(0<t<1\) and \(\sqrt q>\max(A_\theta,B_{\theta,t})\).
Put \(\delta_A=1/2-\log_q A_\theta\) and
\(\delta_B=1/2-\log_q B_{\theta,t}\). For both problems
\eqref{eq:main} holds with any
\begin{equation}\label{eq:eta}
 0<\eta<\min\{(1-\theta)\delta_A,\ \alpha\delta_B/2\},
\end{equation}
where the implied constant may now also depend on \(\theta,t,\eta\).
\end{proposition}

\begin{proof}
We follow \cite[(7.1)--(7.7)]{GWX} with cutoff \(J=\lfloor\theta n\rfloor\).
We can take \(n\) sufficiently large in terms of \(\theta\).
Let \(S^\times\) be the sum restricted by \((F,D)=1\).
If \(\Lambda(F)\ne0\) and \((F,D)\ne1\), then \(F\) is a power of
a prime dividing \(D\). Each such prime gives at most one \(F\) of
degree \(n\), so the cost of restriction is \(O((n+1)^3)\).

\subsection*{Short divisors}
Expand \(\Lambda(G)=-\sum_{C\mid G}\mu(C)\deg C\). The part of
\(S^\times\) with \(j=\deg C\le J\) is
\[
 -\sum_{j=1}^J j
  \sum_{\substack{C\in\M_j\\(C,D)=1}}\mu(C)
  \sum_{\substack{F\in\M_n,\ (F,D)=1\\F\equiv-\sigma D\bmod C}}\Lambda(F).
\]
For squarefree \(C\) in this sum the residue is a unit. With
\(\Phi(C)=\#(\Fq[T]/C)^\times\), Sawin's estimate
\cite[Proposition~8.16]{Sawin} gives
\begin{equation}\label{eq:progression}
 \sum_{\substack{F\in\M_n\\F\equiv-\sigma D\bmod C}}\Lambda(F)
  =\frac{q^n}{\Phi(C)}
    +O_{q,\theta}\big(q^{(n-j)(1-\delta_A)}\big).
\end{equation}
The size hypothesis there is \(q>A_\theta^2\). Imposing \((F,D)=1\)
costs \(O((n+1)^2)\) per modulus by the same prime-power argument.
Since \(\#\M_j=q^j\), the combined errors are
\[
 \ll_{q,\theta} n^2q^{n-\delta_A(n-J)}+n^4q^J.
\]
By \cite[Proposition~6.2]{SS}, for each fixed \(\epsilon>0\),
\[
 \sum_{j=1}^J j \sum_{\substack{C\in\M_j\\(C,D)=1}}
             \frac{\mu(C)}{\Phi(C)}
  =-\sg_q(D)+O_{q,\epsilon}
           \big((q-1)^{-J+\epsilon(J+\deg D)}\big).
\]
Here \(\deg D\le n+1\) and \(\log_q(q-1)>1/2\). Taking
\(\epsilon\) small enough in terms of \(q,\theta\), the last error
after multiplication by \(q^n\) is \(O_{q,\theta}(q^{n-J/2})\).
The two minus signs give \(q^n\sg_q(D)\).
Since \(\delta_A<1/2\) and \(\theta>1/2\), all these errors satisfy
the required bound for \(\eta<(1-\theta)\delta_A\).

\subsection*{Long divisors}
For \(j>J\) write \(G=BC\), \(F=QZ\). Expanding \(\Lambda(F)\)
and replacing divisors of degree \(>n/2\) by their complements gives
two sums. Each runs over
\begin{equation}\label{eq:index}
 \begin{gathered}
 C\in\M_j,\quad B\in\M_{m-j},\quad Q\in\M_k,\quad Z\in\M_{n-k},\\
 BC=D+\sigma QZ,\qquad (QZ,D)=1,\qquad J<j\le m .
 \end{gathered}
\end{equation}
The respective summands and ranges of \(k\) are
\[
 \begin{array}{ll}
  jk\,\mu(C)\mu(Q),&0\le k\le\lfloor n/2\rfloor,\\
  j(n-k)\,\mu(C)\mu(Z),&0\le k\le\lfloor(n-1)/2\rfloor .
 \end{array}
\]
Indeed, a divisor of \(F\) of degree at most \(n/2\) plays the
role of \(Q\) in the first sum. A larger divisor plays the role of
\(Z\) in the second, with \(Q\) its complement. The two signs from
the von Mangoldt expansions cancel. In particular the middle degree
for even \(n\) occurs only in the first sum. We have \((BQ,D)=1\),
and a common divisor of \(B,Q\) would divide \(D\), so \((B,Q)=1\).

Fix \(j,k,B,Q\) satisfying these necessary conditions. Choose \(u\)
of degree less than \(k\) with \(Bu\equiv D\bmod Q\), taking \(u=0\)
if \(Q=1\). Solving \eqref{eq:index} gives
\begin{equation}\label{eq:parameterization}
 C=u+QV,\qquad Z=\sigma(Bu-D)/Q+\sigma BV,\qquad V\in\M_{j-k}.
\end{equation}
For \(\sigma=1\) the term \(BV\) supplies the leading term of \(Z\).
For \(\sigma=-1\), \(D\) and \(BC\) are monic of degree \(n+1\).
The requirement that \(D-BC=QZ\) be monic of degree \(n\) fixes
the coefficient of \(T^{j-k-1}\) in \(V\), with coefficient
\(-1\) in the equation for the leading term of \(D-BC\).
Thus in either case the permissible \(V\) before coprimality are
exactly \(V_0+w\), where \(V_0\) is fixed and
\begin{equation}\label{eq:length}
 \deg w<L,\qquad L=j-k-(m-n)>\alpha n-1.
\end{equation}

For the first sum take \(f_1=C\), and for the second take
\(f_1=C,\ f_2=Z\). Since \(B,Q\) are prime to \(D\), the conditions
\((C,D)=1\) and \((Z,D)=1\) are equivalent by \eqref{eq:index}.
The coefficients of \(w\) are \(a_1=Q\), \(a_2=\sigma B\).
Writing \(b_i=f_i(0)\), we have \((a_1,b_1)=1\) by
\(Bu\equiv D\bmod Q\). In the two-form case
\[
 a_1b_2-a_2b_1=-\sigma D,\qquad
 (a_1,a_2)=1,\qquad (a_1a_2,D)=1 .
\]
Also \(j\ge k+L\) and \(n-k=m-j+L\). These check all the
hypotheses of Proposition~\ref{prop:mu} with \(D_0=-\sigma D\).

\subsection*{Summing over the fixed factors}
For fixed \(B,Q\) let \(M_s(B,Q)\) be the sum of \(\mu(C)\)
for \(s=1\) or \(\mu(C)\mu(Z)\) for \(s=2\), over the solutions
in \eqref{eq:index}. In both cases the degree sum in
Proposition~\ref{prop:mu} satisfies
\begin{equation}\label{eq:book}
 R\le j+n-k=m+L,\qquad e\le m,\qquad
 m\le L/\alpha+O_\theta(1).
\end{equation}
The last inequality follows from \eqref{eq:length}. Since
\(\sqrt q>B_{\theta,t}>t^{-1}\), the proposition gives
\begin{align*}
 |M_s(B,Q)| &\ll_{q,t} q^L K(t)^{2m+2L}(1+t)^m(t\sqrt q)^{-L/2}\\
 &\ll_{q,t,\theta}q^L
   \left(\frac{t^{-1}K(t)^{4+4/\alpha}(1+t)^{2/\alpha}}{\sqrt q}\right)^{L/2}
   =q^{L-\delta_B L/2}.
\end{align*}
At fixed \(j,k\) there are at most \(q^{m-j+k}=q^{n-L}\) choices
of \(B,Q\). The factors outside the inner sums are
\(jk\mu(Q)\) and \(j(n-k)\), of absolute value at most \(mn\).
There are \(O(n^2)\) degree pairs. Thus the entire long-divisor contribution is
\[
 \ll_{q,t,\theta} n^4 q^{n-\alpha\delta_B n/2}.
\]
The strict inequalities in \eqref{eq:eta} absorb the polynomial
factors, proving the proposition.
\end{proof}

\newpage
\section{Explicit field sizes}\label{sec:constants}

\begin{proof}[Proof of Theorem~\ref{th:main}]
As \(\theta\) increases, \(A_\theta\) increases while
\(B_{\theta,t}\) decreases. To obtain a small field threshold we
choose a cutoff for which the two bounds are close. For the larger
saving the prefactors \(1-\theta\) and \(\alpha/2\) in
\eqref{eq:eta} also matter. We take \(t=1/80\), so \(K(t)=83/79\).
The two choices give the following values in \eqref{eq:parameters}.
\[
\begin{array}{cccc}
\toprule
 \theta&\alpha&A_\theta&B_{\theta,t}\\
\midrule
 \rule{0pt}{3.0ex}
 193/250&34/125&2^{193/57}(443/57)\ee<221&
 80(83/79)^{318/17}(81/80)^{125/17}<221\\[2pt]
 13/16&5/16&2^{13/3}(29/3)\ee<531&
 80(83/79)^{84/5}(81/80)^{32/5}<199\\
\bottomrule
\end{array}
\]
Use \(\ee<68/25\), which follows by summing through \(1/5!\)
and bounding the tail by \(7/(6\cdot6!)\). In the first row the
two bounds reduce to the integer inequalities
\begin{align*}
 2^{193}(68\cdot443)^{57}&<(221\cdot25\cdot57)^{57},\\
 80^{17}83^{318}81^{125}&<221^{17}79^{318}80^{125}.
\end{align*}
For the second row use \(2^{1/3}<63/50\) and raise the last
comparison to the fifth power.

Since \(221^{952}<(50\,000)^{475}\), for \(q\ge50\,000\) the first
row gives \(\delta_A,\delta_B>1/2-475/952=1/952\). Hence
\[
 \min\{(1-\theta)\delta_A,\alpha\delta_B/2\}
 >\frac{1}{952}\min\left\{\frac{57}{250},\frac{17}{125}\right\}
 =\frac{1}{7\,000}.
\]

For the second row, \(531^{18}<10^{50}\) and \(199^3<10^7\).
If \(q\ge10^{10}\), we obtain
\[
 (1-\theta)\delta_A>
 \frac3{16}\left(\frac12-\frac5{18}\right)=\frac1{24},
 \qquad
 \frac{\alpha}{2}\delta_B>
 \frac5{32}\left(\frac12-\frac7{30}\right)=\frac1{24}.
\]
Both assertions now follow from Proposition~\ref{prop:range}.
\end{proof}

\subsection*{AI assistance}
OpenAI's ChatGPT was used extensively in developing the argument,
drafting the proofs, preparing the manuscript and checking the numerical
inequalities.

\end{document}